\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,longtable,calc}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage[T1]{fontenc}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Unmarked nine-dimensional universal axial algebras of Jordan type $1/2$ and their radical-ideal quotients over odd finite fields}
\author{Zackary Loevseth}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider the unmarked isomorphism problem posed by Abdalla, Khasraw and Shpectorov for quotients of the nine-dimensional universal algebra of three primitive axes of Jordan type $1/2$. Over an odd finite field, the full parent algebras are classified by explicit parameter strata and square classes, giving ten types over $\mathbb F_3$ and twelve over each larger odd finite field. Using the published ideal classification, we prove that two quotients by ideals in the Frobenius radical are isomorphic exactly when there exists a parent isomorphism carrying one ideal to the other. There are respectively 63 and 75 quotient classes including the zero ideal, of which 53 and 63 use nonzero ideals. Radical lines account for eight and ten of these classes. The proof uses Hermitian sandwich products, including singular and dual-number cases, an ambient-primitivity argument and intrinsic radical-layer invariants. Independent finite computations support the classification over orders three and five, separately from the structural argument. The result is not a lifting statement for a prescribed quotient map and does not concern arbitrary ideals, characteristic two or infinite fields.
\end{abstract}
\section{Problem and conventions}
Gorshkov--Staroletov (GS)~\cite{gs} provide the universal nine-dimensional algebra $A(\alpha,\beta,\gamma,\psi)$ and its multiplication in Table 1. We use Abdalla--Khasraw--Shpectorov (AKS)~\cite{aks}, especially section 2.2 and Question 4, for the parameter and ideal conventions. Their question concerns removing the marking by a generating triple. Fix the basis order
\[
 a,b,c,ab,ac,bc,p=a(bc),q'=b(ac),r=c(ab).
\]
The GS and AKS orders of $ac,bc$ differ; products are indexed by their named words. For the normalized associative symmetric form, $\alpha=(a,b)$, $\beta=(b,c)$, $\gamma=(a,c)$ and $\psi=(a,bc)$. Let $F$ have odd finite order $q$ and $R=A^\perp$ be the radical of that form. Define
\[
 \Theta=\alpha+\beta+\gamma-2\psi-1,\qquad
 \Delta=\psi^2-\alpha\beta\gamma.
\]
Permuting the named axes permutes the first three parameters freely (AKS Remark 2.21). A string such as 0010 denotes a tuple up to this permutation. Isomorphisms are arbitrary $F$-linear multiplicative bijections, not required to preserve axes. We classify $A/I$ for ideals $I\subseteq R$, including $I=0,R$.

The classification is developed first for full parents, then for radical lines and all radical ideals. The published ideal lists and structural facts, including the Jordan universal property, are substantial inputs. Our argument identifies objects after removing the marking.

\section{Classification of full parents}
\textbf{Parent theorem.} The following rows, along with the indicated square classes, form a complete disjoint isomorphism criterion for $I=0$. The binary determinant label $\delta$ is taken modulo squares. For nonzero $\Delta$, split and field refer respectively to its square and nonsquare classes. The column $S$ gives the intrinsic quotient $A/R$; $T_\delta$ is the three-dimensional spin factor with binary pure-plane determinant class $\delta$.
\begin{center}\small
\begin{tabular}{@{}lp{.43\textwidth}p{.30\textwidth}@{}}
\toprule
Row & Condition & $S$\\
\midrule
S0 & $\Delta\Theta\ne0$, split or field & split or unitary matrix Jordan, degree 3\\
S1 & $\Delta=0,\Theta\ne0$, at least two nonzero pairs & symmetric matrices, degree 3\\
S2 & $(x,0,0,0),\ x\ne0,1$; $\delta=x(1-x)$ & $F\oplus T_\delta$\\
S3 & $\Delta\ne0,\Theta=0$, split or field & split or unitary matrix Jordan, degree 2\\
S4 & $\Delta=\Theta=0$ except 0010,1111; $\delta=\alpha(1-\alpha)$ & $T_\delta$\\
0000 & exceptional tuple & $F^3$\\
0010 & exceptional tuple & $F^2$\\
1111 & exceptional tuple & $F$\\
\bottomrule
\end{tabular}
\end{center}
For S4 choose $\alpha,\beta\ne0$, $\alpha\ne1$ after permutation. Two parents are isomorphic exactly when their row (including split versus field) and determinant class, if required, agree. There are ten parent types for $q=3$ and twelve for $q>3$. The proof below incorporates the independent review's ambient-primitivity repair.

\subsection{Matrix construction, including singular cases}\label{matrix-construction-including-singular-cases}

Suppose either \(\Delta\ne0\) or at least two pair parameters are nonzero. Put \(D=F[s]/(s^2-\Delta)\) with \(\bar s=-s\). On the nine-dimensional space of Hermitian \(3\times3\) matrices over D take the product \[
 X\circ Y=(XGY+YGX)/2,
\] where G is Hermitian, with diagonal \(d_i\in F^\times\) and cyclic entries \(x=G_{12}, y=G_{23}, z=G_{31}\). Put \(d=d_1d_2d_3\) and \(N(u)=u\bar u\). Require \[
 (Nx,Ny,Nz)=(\alpha d_1d_2,\beta d_2d_3,\gamma d_3d_1),
 \qquad xyz=d(\psi+s).
\] If \(\alpha\beta\ne0\) after permutation, take \((d_1,d_2,d_3)=(1,\alpha,\alpha\beta)\) and \((x,y,z)=(\alpha,\alpha\beta,\psi+s)\). Otherwise \(\Delta=\psi^2\ne0\). Identify D with \(F\times F\), involution swapping factors, \(s=(\psi,-\psi)\). Take all \(d_i=1\) and \(x=(1,\alpha), y=(1,\beta), z=(2\psi,\gamma/(2\psi))\). Both constructions satisfy the equations.

The three \(e_i=E_{ii}/d_i\) are primitive axes. Indeed the product symmetrizes the associative product \(XGY\) with adjoint involution. For an idempotent e the blocks for e and \(1-e\) in the unitization have Jordan eigenvalues 1 on the e-corner, 0 on the opposite corner and \(1/2\) on the mixed blocks. Block multiplication gives the Jordan fusion rules, inherited by the Hermitian subalgebra since the spectral projections are polynomials in multiplication by e. For \(e_i\) the Hermitian e-corner consists of scalar multiples of \(e_i\) since \(e_i G X G e_i\) has only entry ii and that entry is fixed by the involution.

The symmetric form \(\operatorname{tr}(GXGY)\) is F-valued by adjunction and cyclicity. Cyclicity gives associativity of the form, and each \(e_i\) has norm one. Its four parameters are the three normalized edge norms above and \((xyz+\overline{xyz})/(2d)=\psi\), by matrix multiplication.

These axes generate. On the 12 edge the entry of \(e_1\circ e_2\) is \(x/(2d_1d_2)\). Writing \(p=e_1\circ(e_2\circ e_3)\) and \(q',r\) cyclically, \(p+q'-r\) is supported on that edge with entry \(\bar z\bar y/(2d)\). The two entries are F-independent since \(x\overline{\bar z\bar y}=d(\psi+s)\notin F\), whereas dependent entries give a scalar product with the conjugate. Cyclically we obtain every edge and already have the diagonal. This works even for dual numbers. By the universal property in AKS \S 2.2, the map from A onto this algebra is an isomorphism by dimension.

\subsection{\texorpdfstring{Reduction of \(G\) and separation}{Reduction of G and separation}}\label{reduction-of-g-and-separation}

Congruence \(G'=P^*GP\) gives an isomorphism from the product for \(G'\) to that for G via \(X\mapsto PXP^*\). Scaling G by a nonzero scalar also preserves type, by scaling X correspondingly. Expansion gives \(\det G=-d\Theta\).

If \(\Delta\ne0\), D is split or a quadratic field according to the square class of \(\Delta\). The rank is three if \(\Theta\ne0\) and two otherwise. Indeed rank one would imply \(xyz=d\) by factoring a rank-one matrix, impossible since \(s\notin F\). In the split case the two component matrices are transposes and have equal rank. For either D there is one congruence class at each rank. In the split case this is ordinary row and column equivalence. In the field case one diagonalizes by splitting off nonisotropic vectors and normalizes entries by the surjective norm \(F_{q^2}^\times\to F_q^\times\). A nonzero Hermitian form has a nonisotropic vector by polarization, also testing multiples by s.

Now let \(\Delta=0\) and \(\alpha\beta\ne0\). Write \(G=H+sK\), with H symmetric and K skew. If \(\Theta\ne0\) then H has rank three. If \(\Theta=0\) and the tuple is not 1111, permute so \(\alpha\ne1\) and \(\alpha\beta\ne0\). Indeed two nonzero parameters both equal to one and the third zero give \(\Theta=1\), and three ones force \(\psi=1\) when \(\Theta=0\). The leading binary minor is \(\alpha(1-\alpha)\ne0\), so H has rank two. In both ranks the skew part can be killed by congruence with \(1+sZ\), which adds \(HZ-Z^tH\) to K. In diagonal coordinates for H each pair of indices has at least one nonzero diagonal entry, so the equations on the skew entries can be solved independently.

Over F a nonsingular symmetric form is classified by dimension and determinant modulo squares. Indeed after diagonalization, a binary diagonal form with nonzero coefficients u,v represents 1 since the sets \(uF^2\) and \(1-vF^2\) each have \((q+1)/2\) elements and meet. Split off ones repeatedly. In odd dimension scaling can change the determinant class arbitrarily. Thus the dual-number rank-three case has one type, and rank two has at most the two types indexed by \(\alpha(1-\alpha)\). That class is independent of the allowed permutation, as also follows from the intrinsic binary invariant below. Explicitly, when \(\Theta=\Delta=0\), \((\alpha\beta-\psi)^2=\alpha(1-\alpha)\beta(1-\beta)\) and its permutations give the same class for every eligible coordinate.

For necessity use the quotient by the intersection of maximal ideals, equal to the radical of the normalized form by AKS Lemma 7.3 and its proof. With G diagonal as above and nonzero part of size h, this quotient is the upper h-block with its induced product, reducing modulo s in the dual-number case. Indeed the trace form ignores all other entries, since it is fixed under the involution and in dual numbers has no s-part. On the indicated block it is nondegenerate by the diagonal coordinates and the nondegenerate pairings on opposite edges (ordinary scalar multiplication for the reduced symmetric case, and the quadratic trace pairing otherwise).

For \(\Delta\ne0\) this gives dimension \(h^2\), with h=2 or 3. The split quotient is \(M_h(F)^+\) and the field quotient consists of self-adjoint endomorphisms of a nondegenerate Hermitian space. Both are simple: after extending to an algebraic closure they become \(M_h^+\), where diagonal Peirce projections isolate diagonal entries and unordered edge pairs. A nonzero edge pair multiplied by a suitable matrix unit gives a nonzero diagonal component. A diagonal unit in an ideal gives its incident matrix units by multiplication, hence all diagonal units and the whole algebra. The two F-types differ by the number of idempotents with one-dimensional 1-eigenspace. These are precisely rank-one projections, since the corner for rank k has dimension \(k^2\). In the split case each image line has \(q^{h-1}\) complementary hyperplanes, giving \(q^{h-1}(q^h-1)/(q-1)\) projections. In the field case each nonisotropic line gives exactly one projection, at most \((q^{2h}-1)/(q^2-1)\) in total, strictly less for h=2,3.

For dual numbers the quotient dimensions are six and three. In rank two the quotient identifies by \(X\mapsto XH\) on the nonzero block with the self-adjoint endomorphisms for \(\operatorname{diag}(1,\delta)\), where \(\delta\) represents the binary determinant class. It is the spin factor with identity and traceless part \[
 \begin{pmatrix}u&\delta v\\v&-u\end{pmatrix},
 \qquad Q(u,v)=u^2+\delta v^2.
\] The square is Q times the identity. This plane is intrinsic: it consists of zero and the nonscalar elements with scalar square, by expanding the square after adding a scalar. Thus its determinant class is invariant. This algebra is simple: an ideal containing a nonzero pure vector contains the identity by nondegeneracy. For an element with nonzero scalar part, multiplying by a nonzero vector orthogonal to its pure part gives such a vector.

\subsection{Disconnected and exceptional parameters}\label{disconnected-and-exceptional-parameters}

For \((\alpha,0,0,0)\) with \(\alpha\notin\{0,1\}\), the quotient is \(F\oplus B\) with \(B=\langle a,b\rangle\) the simple toric line (AKS Proposition 7.4). Directly from GS Table 1 its identity is \((a+b-2ab)/(1-\alpha)\). Relative to this identity the pure vectors \(2a-1,2b-1\) square to 1 and have product \(2\alpha-1\). They and the identity are independent, so B is a spin factor of binary determinant \(4\alpha(1-\alpha)\). This invariant distinguishes the quotient types. Conversely an isomorphism of two such B's exists for equal determinant classes by the binary form argument. In the target take the transported pair and retain c.~We must justify their ambient primitivity, not just their axis status. The transported elements are nontrivial idempotents of the toric line because an isomorphism preserves its zero and identity. Extend scalars to an algebraic closure \(K\). Write the toric line as \(Kj\oplus V\), where \(j=1_B\) and \(v^2=Q(v)j\). The determinant of \(Q\) is nonzero. The nontrivial idempotents are precisely \(e=(j+v)/2\) with \(Q(v)=1\); within the line their eigenspaces are \(Ke,K(j-e),v^\perp\) with eigenvalues \(1,0,1/2\). AKS Proposition 2.22 over \(K\) makes each such element an axis of the ambient algebra. The ambient projector \(P_e=2L_e^2-L_e\) onto its 1-space is polynomial in \(v\). For idempotent matrices, both \(\operatorname{rank}P_e\ge k\) and \(\operatorname{rank}P_e\le k\) are open conditions by minors, the latter using \(I-P_e\). Thus this rank is locally constant. Over \(K\) the nonsingular binary form is split, so \(Q(v)=1\) is equivalent to \(uv=1\), an irreducible curve. The rank equals one at the named primitive axis \(a\) and hence everywhere. Rank is unchanged by base extension, proving primitivity in the full target over \(F\). This repair avoids trace-based rank identification in characteristic three. They generate B and together with c generate A. Their parameter is preserved by \(2x(xy)-xy=(x,y)x\) for a primitive axis x (AKS Lemma 6.1). For every \(u\in B\), including the transported pair's product, the original orthogonality \(c\perp B\) gives \(2c(cu)-cu=0\). The same identity forces orthogonality under the transported triple's normalization, so the other three parameters vanish. Universality and dimension give an isomorphism of the full algebras.

The remaining tuples up to permutation are 0000, 1000 and 1111. By AKS Proposition 6.8 their intrinsic quotients are \(F^3,F^2,F\) respectively. All rows are now separated by quotient dimension, simplicity, and the within-row invariants above. In particular the two dimension-four alternatives are simple versus a direct sum and the dimension-three alternatives are simple versus \(F^3\).

\subsection{Number of ordered parameter tuples per parent type}\label{number-of-ordered-parameter-tuples-per-parent-type}

Write \(\chi\) for the quadratic character, with \(\chi(0)=0\), and \(e=\pm1\). Let \(n_e=(q-2-e)/2\). We count ordered parameter tuples, before identifying permutations.

\begin{itemize}
\tightlist
\item
  For \(\Delta\ne0\) of sign e and \(\Theta=0\) the count is \(U_e=(q^3-q^2-1+e(3q^2-4q))/2\). For \(\Theta\ne0\) it is \((q^3(q-1)+e q(q-1)(2q-1))/2-U_e\).
\item
  For the dual-number rank-three case it is \(q^3-q^2-3q+4\). For rank two with \(\chi(\alpha(\alpha-1))=e\) it is \(n_e(q+2-e)\). The disconnected toric row with that sign has \(3n_e\) tuples. This sign uses the negative of the determinant, a fixed relabelling.
\item
  The three exceptional counts are 1, 3 and 1.
\end{itemize}

Indeed a monic quadratic summed under \(\chi\) gives \(q-1\) for a repeated root and \(-1\) otherwise, by completing the square and counting solutions to \((x-y)(x+y)=c\) for a fixed scalar c.~There are q\ensuremath{-}1 solutions for nonzero c and 2q\ensuremath{-}1 for zero c.~Thus \(n_e\) counts the values of \(\alpha\) of that sign. Globally \(\Delta=0\) has \(q^3\) solutions since the sum of \(\chi(\alpha\beta\gamma)\) vanishes. Summing \(\chi(\Delta)\) first over \(\psi\) gives \(q(q-1)(2q-1)\) by the quadratic rule, with repeated root exactly when \(\alpha\beta\gamma=0\).

On \(\Theta=0\), eliminate \(\psi\). Then \(4\Delta=(\gamma+\alpha+\beta-1)^2-4\alpha\beta\gamma\) has discriminant \(16\alpha(\alpha-1)\beta(\beta-1)\) as a quadratic in \(\gamma\). Its zero count is \(q^2+1\) by summing one plus the character of the discriminant. Its character sum is \(q(4q-4)-q^2\) since \(4q-4\) pairs give repeated roots. This proves the first counts. Among simultaneous zeros each fixed \(\alpha\) of sign e gives \(q-e\) choices for the other pair parameters. For \(\alpha=0,1\) the respective relations are \(\gamma=1-\beta,\gamma=\beta\), each adding \(n_e\) choices of sign e after excluding the exceptions. The disconnected and exceptional counts are immediate, and subtracting within \(\Delta=0\) gives the remaining count. All rows occur except that \(n_+=0\) for \(q=3\). In particular the sole binary determinant class occurring over \(\mathbb F_3\) is square, with census sign minus. This establishes the parent classification and its counts.
\section{Classification of radical-ideal quotients}
\textbf{Quotient theorem.} For two parents $A,A'$ and ideals $I\subseteq R$, $I'\subseteq R'$,
\[
 A/I\cong A'/I' \iff \text{there exists } f:A\cong A'\text{ with }f(I)=I'.
\]
This is a statement of existence, not lifting of a specified quotient isomorphism. For radical lines the complete invariant is the isomorphism type of $A/R$ and whether $AI=0$.

By the proof of AKS Lemma 7.3, $R$ is the intersection of maximal ideals of $A$. Ideal correspondence gives this intersection in $A/I$ as $J=R/I$. Thus $S=(A/I)/J$ and $\dim I=9-\dim(A/I)$ are intrinsic and the parent theorem recovers the parent type. After fixing the parent, a parent map induces a quotient map, proving sufficiency. We separate all proposed ideal orbits by intrinsic quotient data to prove the converse. The structural argument uses AKS Theorem 7.1, Theorem 4.3, Proposition 4.6 and the lists in sections 5--6, especially Table 9.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Parent & Number of types & Orbit counts by ideal dimension $0,1,\ldots$\\
\midrule
S0 & 2 & 1\\
S1 & 1 & 1,0,0,1\\
S2 & $m$ & 1,1,0,1,0,1\\
S3 split & 1 & 1,1,0,1,0,1\\
S3 field & 1 & 1,1,0,0,0,1\\
S4 & $m$ & 1,1,1,2,1,1,1\\
0000 & 1 & 1,1,1,2,1,1,1\\
0010 & 1 & 1,2,2,3,3,3,2,1\\
1111 & 1 & 1,1,1,2,3,3,2,1,1\\
\bottomrule
\end{tabular}
\end{center}
The counts are per parent type; $m=1$ for $q=3$ and $m=2$ otherwise.

For parameters all of whose pair entries lie in \{0,1\}, AKS Table 9 places the four additional nonsimple patterns in S1 or split S3 by their ideal lists. S0 and S1 have at most one ideal of each dimension. In S3 only the split case has a repeated dimension, with two ideals of dimension three. In the matrix model take G=diag(1,1,0) on the split component, so the product on arbitrary matrices is the symmetrized sandwich. Matrices supported on the last row, or on the last column, give these ideals and transpose exchanges them. In S4 the two ideals of dimension three are D\textsubscript{0}+M and D\textsubscript{1}+M in AKS notation. Only the first lies in the unique five-dimensional ideal D\textsubscript{0}+U. Thus just its quotient has a two-dimensional ideal, by ideal correspondence.

\subsection{Lifting generator changes}
Here is a device for the other cases. Use R\textsuperscript{1}=R and R\textsuperscript{i+1}=RR\textsuperscript{i}, products denoting spans. In the cases where we lift generators below, the displayed structures give a terminating filtration by ideals with R\textsuperscript{i}R\textsuperscript{j} contained in R\textsuperscript{i+j}. This is used only for these checked structures, not for arbitrary nonassociative algebras. On successive layers of R the original axes have only eigenvalues 0 and 1/2. Any replacements congruent to them modulo R have the same layer actions.

Suppose three idempotents in A/R\textsuperscript{2} agree with the named axes modulo R and generate A/R\textsuperscript{2}. Lift successively across square-zero kernels R\textsuperscript{i}/R\textsuperscript{i+1}. For a lift e with t=e\textsuperscript{2}\ensuremath{-}e in such a kernel, the Jordan identity gives e(et)=e\textsuperscript{2}t=et. Hence (2L\textsubscript{e}\ensuremath{-}1)\textsuperscript{2}t=t and e\ensuremath{-}(2L\textsubscript{e}\ensuremath{-}1)t is idempotent. The lifted triple generates A. Indeed its generated subalgebra meets R in a space surjecting onto R/R\textsuperscript{2}. Successive products then cover R\textsuperscript{i}/R\textsuperscript{i+1} by the filtration rule, so the subalgebra contains R. Each lift is primitive since its image in S is primitive and there is no 1-eigenvector in R. We use here the standard Peirce rules for Jordan idempotents in characteristic different from two, as in AKS \S 1. The form is unchanged on the triple and its products modulo R. Universality and dimension give an automorphism with the prescribed action modulo R\textsuperscript{2}.

\subsection{S2 and 0000}\label{s2-and-0000}

In S2 put n=ac, o=bc and l=p+q\ensuremath{\prime}\ensuremath{-}r. From GS, R is spanned by n,o,p,q\ensuremath{\prime},r, R\textsuperscript{2}=Fl (in particular n\ensuremath{\cdot}o=l/4), Rl=0, al=bl=l/2, cl=0. On R/R\textsuperscript{2} put N=(n,p), M=(q\ensuremath{\prime},xo/4). Componentwise,

\[aN=N/2,\quad bN=M,\quad aM=xN/4,\quad bM=M/2.\]

Here $c$ acts by $1/2$. Thus u \ensuremath{\mapsto} (au,bu) is a bijection onto span(N) \ensuremath{\times} span(M) since the coefficient determinant is (1\ensuremath{-}x)/4. The two by two scalar matrices for a,b generate the full matrix algebra on the N,M index. Indeed their images are the two coordinate lines, their defining row functionals are independent, and the cross products give the other two image-functional pairs. Thus the invariant planes are exactly the spans of matching linear combinations of N and M, one for each projective coefficient pair.

Every invertible simultaneous mixing T of the two entries of N and of M is achieved. Keep a,b and change c to c+u modulo R\textsuperscript{2} with au=Tn\ensuremath{-}n and bu=To\ensuremath{-}o. This is idempotent, and n,o and then p=ao,q\ensuremath{\prime}=bn transform by T. These span R/R\textsuperscript{2} and the images generate S. Apply the lifting device. The planes form one orbit, hence so do all three-dimensional ideals, which contain Fl by AKS. All other dimensions are unique.

In 0000 use AKS Theorem 6.10. Here R\textsuperscript{2}=U=span(p,q\ensuremath{\prime},r), as the three mixed products among ab,ac,bc are the three u\textsubscript{i}/4 in some order and RU=0. Axis permutations suffice in every dimension except three. In dimension three U is intrinsic and distinct from all other cases by the vanishing of J\textsuperscript{2}. Up to permutations each other ideal is spanned by ab+t u\textsubscript{1},u\textsubscript{2},u\textsubscript{3} where u\textsubscript{1}=p+q\ensuremath{\prime}\ensuremath{-}r and the other two are its permutations. Replacing a by a+2s u\textsubscript{1} fixes b,c and adds s u\textsubscript{1} to ab while fixing ac,bc,p,q\ensuremath{\prime},r. This is an automorphism by universality, since the new a is idempotent, primitive by the 0 and 1/2 layer actions in AKS \S 6.3.1, and the nine images form a basis. Thus these other ideals form one orbit.

\subsection{The parent 0010}\label{the-parent-0010}

Use AKS Theorem 6.14 with h=ab, j=bc, H=span(h,j), E=span(e\textsubscript{1},e\textsubscript{2}). Their other basis vectors are

\[
\begin{aligned}
v&=p-q'+r,& w&=(a+c)/2-ab-ac-bc+p+q'+r,\\
e_1&=-ab-bc+p+q'+r,&e_2&=p-bc/2,\\
g&=ac+2bc-c-p-q'-r.
\end{aligned}
\]

Substitution in GS gives all nonzero radical products up to symmetry as

\[
\begin{gathered}
g^2=w/2,\quad gh=(-e_1+2e_2)/4,\quad gj=(2e_2-v)/4,\quad jh=v/4,\\
e_1h=e_1j=-v/4,\quad e_2h=-v/8.
\end{gathered}
\]

Thus R\textsuperscript{2}=Fw+Fv+E, R\textsuperscript{3}=Fv, R\textsuperscript{4}=0. By AKS Table 7 the weights for a,b on successive layers are

\[
\begin{array}{c|cc}
R/R^2&g\ (1/2,0)&H\ (1/2,1/2)\\
R^2/R^3&w\ (0,0)&E\ (0,1/2)\\
R^3&v\ (1/2,0)&
\end{array}
\]

Modulo R\textsuperscript{2} keep a and change b,c to b+u,c+z with u,z in H. These are idempotents, since c agrees with a modulo R. The new h,j are h+u/2,j+(u+z)/2. We can prescribe any basis change of H. The word (a\ensuremath{-}c)/2\ensuremath{-}ab+bc is g+w and evaluating it on the new triple changes it by \ensuremath{-}z/2\ensuremath{-}u/2+(u+z)/2=0 modulo R\textsuperscript{2}. Thus the new triple generates there. The lifting device realizes GL(H), and multiplication by g identifies H with the E component modulo R\textsuperscript{3} equivariantly (determinant \(-1/8\) in the displayed bases).

The AKS list can be read by recording the surviving dimensions in each of the five displayed weight spaces after passing to J/J\textsuperscript{2}, J\textsuperscript{2}/J\textsuperscript{3} and J\textsuperscript{3}. These dimensions are intrinsic even if the two primitive idempotents of S are interchanged, since within each layer the spaces differ in the number of nonzero weights. For clarity the ideals fall into exactly the following groups. Here W is 0 or Fw and H\textsubscript{0} is any subspace of H.

\begin{longtable}[]{@{}llr@{}}
\toprule\noalign{}
Group of ideals & Surviving dimensions in order \(g,H,w,E,v\) & Count \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(W\) & \((1,2,s,2,1)\) & 2 \\
\(W+Fv+E_0\) (\(E_0\subseteq E\)) & \((1,2,s,j,0)\), \(0\le j\le2\) & 6 \\
\(W+N_\ell\) (\(\ell\) projective) & \((1,1,s,1,0)\) & 2 \\
\(W+Fv+E+H_0\) (\(H_0\ne0\)) & \((1,j,s,0,0)\), \(0\le j\le1\) & 4 \\
\(R^2+Fg+H_0\) & \((0,j,0,0,0)\), \(0\le j\le2\) & 3 \\
\end{longtable}

Here \(s=0,1\) denotes the surviving dimension of \(Fw\).

In the third group N\ensuremath{\ell} kills v, one E direction and one H direction. The H direction is spanned by \ensuremath{\lambda}h\ensuremath{-}(2\ensuremath{\lambda}+\ensuremath{\mu})j/2 for \ensuremath{\ell}={[}\ensuremath{\lambda}:\ensuremath{\mu}{]}, by the AKS formula. The change of projective coordinates has determinant \(-1/2\), hence it parametrizes the group bijectively for fixed W. The five surviving dimensions recover the group, W when applicable and the indicated subspace dimensions. The GL(H) action just constructed is transitive on each resulting set, since each parameter is recovered from the projected H or E subspace. This gives 2+6+2+4+3=17 orbits.

\subsection{The parent 1111}\label{the-parent-1111}

Use AKS Theorem 6.17 and Table 8. Write
\[
 D'_1=\operatorname{span}(b-a,c-a),\quad
 K=\operatorname{span}(\kappa_a,\kappa_b,\kappa_c),\quad
 P=\operatorname{span}(P_a,P_b,P_c).
\]
Let $w=P_a+P_b+P_c$. For $\{x,y,z\}=\{a,b,c\}$, put
\[
 \kappa_x=yz-(y+z)/2,\qquad P_x=x(yz)-(xy+xz)/2 .
\]
Here

\[R=D_1'+K+P,\quad R^2=K+P,\quad R^3=P,\quad R^4=Fw,\quad R^5=0.\]

For $d=\sum t_x x$ with $\sum t_x=0$, AKS Lemma 6.18 gives
\[
 d^2=2\sum t_y t_z\kappa_x,\qquad d\kappa_x=t_xP_x,\qquad dP_x=t_x w/4.
\]
The first sum cycles the distinguished index $x$. GS gives $\kappa_x^2=0$, $\kappa_x\kappa_y=-w/4$ for distinct indices, $KP=P^2=0$. In particular multiplication identifies $\operatorname{Sym}^2(R/R^2)$ with $R^2/R^3$. The three coordinate quadratics $t_bt_c,t_at_c,t_at_b$ are independent on the plane $\sum t_x=0$. The common layer weights are $1/2,0,1/2,0$ in order.

Keep a and prescribe b\ensuremath{-}a,c\ensuremath{-}a modulo R\textsuperscript{2} as any basis of R/R\textsuperscript{2}. The new b,c are idempotents there and the triple generates. Therefore GL(R/R\textsuperscript{2}) acts by lifted automorphisms, inducing its symmetric square on R\textsuperscript{2}/R\textsuperscript{3}.

For dimensions two and three the ideals Fw+Fm and M\textsubscript{m} in AKS are each indexed by lines of P/Fw. Each M\textsubscript{m} intersects P in Fw+Fm and projects onto the line of \ensuremath{\kappa}\textsubscript{m} in R\textsuperscript{2}/R\textsuperscript{3}. If m=\ensuremath{\sum} \ensuremath{\mu}\textsubscript{x}P\textsubscript{x}, put t\textsubscript{a}=\ensuremath{\mu}\textsubscript{b}\ensuremath{-}\ensuremath{\mu}\textsubscript{c} and cyclically. This identifies P/Fw linearly with the sum-zero plane (kernel \(Fw\) and rank two, also in characteristic three), and the AKS formula gives \ensuremath{\kappa}\textsubscript{m}=d\textsuperscript{2}/2. Thus these projected lines are precisely the distinct square lines of Sym\textsuperscript{2}(R/R\textsuperscript{2}), a single orbit. This proves transitivity for both families. The extra dimension-three ideal P is distinguished by J\textsuperscript{3}=0.

In dimensions four and five the ideals are P+K\textsubscript{0} with K\textsubscript{0} a line or plane in K. Its image in R\textsuperscript{2}/R\textsuperscript{3} is exactly the kernel of the intrinsic multiplication Sym\textsuperscript{2}(J/J\textsuperscript{2}) \ensuremath{\to} J\textsuperscript{2}/J\textsuperscript{3} under the above identification. Lines of binary symmetric tensors, and dually annihilator lines for planes, have three GL\textsubscript{2} orbits by the binary form argument in the parent classification, namely rank one and the two nonsingular determinant classes. Thus quotient isomorphism cannot merge these orbits, and each is realized by the lifted action.

In dimension six the extra ideal R\textsuperscript{2} is distinguished by J\textsuperscript{2}=0. The other ideals Q\textsubscript{d} and the dimension-seven ideals R\textsuperscript{2}+Fd each project bijectively as families onto the lines of R/R\textsuperscript{2} by AKS Table 8, so each family is transitive. Dimensions zero, one and eight are unique. This gives 15 orbits.

\section{Counts and independent finite certificates}
The ideal table separates every proposed orbit by intrinsic quotient structure; each merger is induced by a parent map. This proves the quotient criterion. In dimension one only 0010 has two orbits under the same $S$, namely $Fw,Fv$, with $Aw=0$ and $av=v/2$. The annihilation predicate is invariant by the parent criterion, not by an assumption that $I$ is visible in the quotient.

Summing gives $8+2m$ parent classes, $6+2m$ line classes and $51+12m$ classes in total. Subtracting the parents gives $43+10m$ classes with nonzero kernel. Marked inputs are ordered parameter tuples paired with ideals of their specific parents. The following marked counts for larger fields are for $\mathbb F_5$ specifically.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Scope & Marked $\mathbb F_3$ & Classes $\mathbb F_3$ & Marked $\mathbb F_5$ & Classes $q>3$\\
\midrule
All $I\subseteq R$ & 400 & 63 & 1564 & 75\\
$I=0$ & 81 & 10 & 625 & 12\\
$0\ne I\subseteq R$ & 319 & 53 & 939 & 63\\
$\dim I=1$ & 36 & 8 & 140 & 10\\
\bottomrule
\end{tabular}
\end{center}
The line row is a subset of the nonzero row, and full parents are counted once in the total.

\subsection{Full-parent certificates}
The original and independent finite checks over $\mathbb F_3$ agree on the following computed data. Accepted counts are ordered triples admitted as named axis images across all sources, as opposed to generation by arbitrary idempotents.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Target & Tuples & Generating & Accepted & $|\operatorname{Aut} A|$\\
\midrule
0000 & 1 & 4723920 & 944784 & 944784\\
0001 & 16 & 248832 & 248832 & 15552\\
0002 & 26 & 2336256 & 292032 & 11232\\
0010 & 3 & 629856 & 629856 & 209952\\
0020 & 3 & 5878656 & 839808 & 279936\\
0110 & 13 & 1213056 & 151632 & 11664\\
0220 & 6 & 419904 & 419904 & 69984\\
1110 & 11 & 1064448 & 133056 & 12096\\
1111 & 1 & 314928 & 314928 & 314928\\
2221 & 1 & 31104 & 31104 & 31104\\
\bottomrule
\end{tabular}
\end{center}
Every isomorphism must map axes to idempotents with eigenspace dimensions $(1,4,4)$ for eigenvalues $(1,0,2)$, and the nine indicated words must be independent. The primitive projector identity forces the four parameters for a successful triple, and all ordered basis products are checked. One actual map from every source to a target is retained. The maps for a fixed source and target form a torsor for the automorphism group; all ten group orders are distinct.

The independent exhaustive search tests all $3^9$ vectors per target and 36,373,989 unordered distinct nonzero idempotent triples. All 315,891 pairs fail generation. The tests distinguish generation from independence of the nine words. A separate arithmetic implementation verifies all 81 saved maps and the compositions for the 1,279 equal-type ordered source pairs; the other 5,282 are separated by computed automorphism orders. The original checks also use certified automorphism orbit/stabilizer reduction, accounting for each triple with successive orbit sizes. All checks are exact, not sampling. The independent review also verifies product-preserving maps for 625 and 2,401 tuples at orders five and seven and checks the cardinality formulas over 14 fields, enumerating 8,864,222 tuples. These larger-field checks do not exhaustively enumerate triples.

\subsection{Radical-ideal certificates}
The original two $\mathbb F_3$ searches enumerate radical ideals by closing every projective line under basis multiplications and taking sums, and by growing invariant subspaces in the dual from the three axis functionals. The invariant span in the latter is the row space of the form, by associativity and generation; annihilators give the required ideals. Extending by every projective direction modulo the current subspace and closing is exhaustive by induction inside any desired invariant space. Both check invertible parent maps on all products and ideal images.

The independent C++ checker uses stability under multiplication by $a$: an ideal is a direct sum of subspaces of its 0 and $1/2$ eigenspaces in $R$. It enumerates these by reduced row echelon bases and tests each sum under all basis multiplications, checking 72,537 candidates at order three and 1,630,817 at order five. It computes the normalized form from Peirce projections and associativity. Proposed class labels guide the map search, but every accepted map is verified for multiplication and ideal image. Representatives are distinguished by exact histograms of multiplication rank and the predicates $x^2=x$, $x^2=0$. A separate Python replay constructs multiplication using the three axis actions and Miyamoto involutions, checks all 81 ordered products of each of the 1,964 maps, ideal image and inclusion, all 138 quotient histograms and the line invariant.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Field/quantity & 0&1&2&3&4&5&6&7&8\\
\midrule
$\mathbb F_3$ marked &81&36&28&111&49&60&27&7&1\\
$\mathbb F_3$ classes &10&8&5&12&8&11&6&2&1\\
$\mathbb F_5$ marked &625&140&52&403&95&188&51&9&1\\
$\mathbb F_5$ classes &12&10&6&15&9&13&7&2&1\\
\bottomrule
\end{tabular}
\end{center}
The columns are $\dim I$. The original ranks-only shortcut gave 62 histograms for 63 classes: two equal-rank-count classes have 14 and 2 nonzero square-zero elements respectively. The combined signature distinguishes these finite representatives, not a purported general complete invariant. The general classification follows from the structural arguments and published AKS lists, independently of these computations.

\section{Dependencies, reproducibility and limits}
The independent parent review supplied the ambient-primitivity argument incorporated above and an alternative symbolic toric transport formula. The radical-ideal reviewer independently verifies the layer algebra and projector argument, including characteristic three. GS and AKS supply the multiplication, universal and Jordan properties, ideal classification, marked objects and some earlier generator changes and ideal-family exchanges. Their main structural results used here are not presented as new nor re-proved. The source's missing closing parenthesis for the square of $q'$ is interpreted with $1/16$ multiplying its whole line, confirmed by generic symbolic multiplication.

Historical offline replays use Python, NumPy, SymPy, and C++17 (the independent parent enumerator uses OpenMP). The stored certificates retain full word-image maps, ideal bases, counts, product checks and relevant source hashes. A minimal author-approved supplement should include the exact certificates and reproduction instructions, subject to source permissions; third-party PDFs and unnecessary private logs are not required. These computations were not rerun in manuscript preparation. No Lean proof or external human peer review is claimed.

Classical finite-field forms, Jordan Peirce theory, Hermitian homotopes, spin factors and idempotent lifting are established tools. The parent result is counted only once; the extension identifies the orbits for all radical-ideal kernels. The archived literature screens were incomplete and do not establish priority. No inference concerns infinite fields, characteristic two, arbitrary ideals outside the Frobenius radical, other axial algebras or the lifting of a prescribed map.

\paragraph{AI-assisted work (provisional disclosure).}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. AI tools were used in mathematical development, exact computational verification and independent automated review, including the ambient-primitivity clarification.

\end{document}